\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=157mm,textheight=239mm,headheight=14pt,headsep=16pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array,tabularx}
\usepackage[hyphens]{url}
\definecolor{ink}{HTML}{183B50}
\definecolor{sea}{HTML}{16625D}
\definecolor{CrossRef}{HTML}{B51F38}
\definecolor{CiteLink}{HTML}{1753AE}
\definecolor{PaperLink}{HTML}{00734F}
\usepackage[colorlinks=true,linkcolor=CrossRef,citecolor=CiteLink,urlcolor=PaperLink,filecolor=PaperLink,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist{leftmargin=2em,topsep=3pt,itemsep=2pt}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}}
\allowdisplaybreaks[2]
\title[Inertia in elliptic division fields]{Inertia and independence in division fields\\ of elliptic curves with cyclic isogenies}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\date{Revised version of the \href{https://www.alphaxiv.org/abs/2612.elliptic-curve-division-fields-inertia}{alphaXiv preprint}, 15 December 2026}
\hypersetup{pdftitle={Inertia and independence in division fields of elliptic curves with cyclic isogenies},pdfauthor={Santiago Pineda Montoya},pdfsubject={Implications of Beal's conjecture, XIIIa}}
\begin{document}
\begin{abstract}
For elliptic curves over $\mathbb Q$ with a rational cyclic
$8$-isogeny we give a local proof of full Galois image away from
six. At a suitable pole $q$ of $j$ we determine the largest
unramified subfield and the intersection with prime-to-$q$
division fields of potentially good curves. The latter acquires
a cyclic factor of degree $\gcd(q-1,12)$ when $q$ divides the level.
A pairwise criterion, valid even at the residue characteristic,
certifies the joint image of $r$ curves using $\lceil\log_2 r\rceil$
prescribed primes outside three.
In the two isogeny families of degrees six and eight we construct
one set of reduced parameters $t/u>1$ with
$O_\epsilon(X^{2/3+\epsilon})$ omissions among $tu^6\le X$.
The full joint image away from six holds on this infinite set
even after arbitrary quadratic twists. These results are
unconditional. Under a classification of primitive sums we give
explicit bounds for poles working at all levels simultaneously
on individual curves.
\end{abstract}
\maketitle
\markboth{Implications of Beal's conjecture, XIIIa}{Inertia in elliptic division fields}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
For a positive integer $n$, the Galois action on the $n$-torsion of
a rational elliptic curve $E$ determines its division field. A pole
of $j(E)$ gives a source of unipotent inertia, but its order matters.
A pole of order divisible by $\ell$ may tell us little at level $\ell$.
We ask when a pole can be chosen independently of the level and how
far its inertia group determines intersections with other towers.

Lemos~\cite{L} proves residual surjectivity above $37$ for non-CM
curves admitting a nontrivial rational cyclic isogeny.
Finnerty, Genao, Mayle and Rakvi~\cite[Proposition~18(3)]{FGMR}
already give $\ell$-adic surjectivity for $\ell\ge5$ for non-CM
curves admitting a rational $2$-isogeny and no rational isogeny of
larger prime degree. A rational cyclic $8$-isogeny is in that setting.
Indeed, a second isogeny of odd prime degree $p$ would yield a
rational cyclic $8p$-isogeny, excluded by the Mazur--Kenku list
\cite[Theorem~5.1]{MK}. The pole calculation below also rules out
complex multiplication, since a CM invariant is an algebraic
integer. Our aim is to identify the inertia groups responsible for
the image and to separate the actions on several curves at once.

\subsection*{Relation to earlier and concurrent work}
Simultaneous large images with common determinant have an earlier
model in the Serre tuples of Daniels, Hatley and Ricci
\cite[Theorem~4.2 and Remark~4.3]{DHR}. Here the kernel of
the cyclic $8$-isogeny contains a unique element of order two,
necessarily rational. Hence the mod-two image fixes a nonzero
vector, ruling out a Serre curve. The point of the construction
is to prescribe isolating inertia in this isogeny family at levels
prime to six. The individual surjectivity conclusion already
follows from~\cite[Proposition~18(3)]{FGMR} as explained above.
The statements that require a common pole across all levels
are distinguished below from the simultaneous construction.

Lombardo~\cite{Lombardo} bounds the adelic index for products
of pairwise geometrically non-isogenous non-CM elliptic curves.
We use the classical subdirect product argument in an exact
form and give a local way to exclude the exceptional pairs.
Theorem~\ref{thm:pair} allows shared poles. Only one distinguishing
place per pair is needed when the place also passes the
residue-characteristic test. Corollaries~\ref{cor:bits}
and~\ref{cor:countable} give finite and countable constructions.

Jones~\cite{Jones} proved maximality for almost all tuples of
fixed length among general elliptic curves.
Theorem~\ref{dense} selects a single set in two rational
one-parameter families of curves with cyclic isogenies. The
set has density one for each fixed denominator. Every finite
subtuple, of any length and mixing the two families, has the
full common-determinant image away from two and three.
The estimate counts repeated factors in products of linear
forms. Passing to a reduced ratio allows a different weight
for primes occurring to order at least five on only one side.
A spacing argument for two cubics then bounds the number of
pairs requiring deletion.

\subsection{Proof strategy and dependencies}
Section~\ref{sec:mod8} expresses the denominator of $j$ using four
linear forms. Classical generalized Fermat results suffice to
produce poles for each fixed $\ell$. The stronger assertion with one
choice for every $\ell$ will use only the first of the following two
statements. A positive sum $A+B=C$ is primitive if $\gcd(A,B)=1$.
It is fourth-full outside a set $S$ if every prime outside $S$
dividing $ABC$ has exponent at least four.
\begin{hypothesis}\label{hyp:sum}
Up to interchanging $A$ and $B$, the following classifications hold
for primitive positive sums.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item Outside $\{2\}$ the only fourth-full sum is $1+1=2$.
\item Outside $\{2,3\}$ the fourth-full sums are
$1+1=2$, $1+2=3$, $1+3=4$, $1+8=9$.
\end{enumerate}
\end{hypothesis}
Part (ii) implies (i). These are conditional consequences of the
spectral comparison and local estimates in the companion
paper~\cite[Theorem~1.1 and Hypothesis~2.1]{I}. We do not infer
either statement from Beal's assertion about sums of perfect powers.
Section~\ref{sec:inertia} passes from the pole orders to field
equalities. The computation of the maximal abelian part in
Proposition~\ref{prop:abelian} uses the quadratic intermediate
covers of $X_0(5)$ and $X_0(13)$ inside the respective
$X_1$-covers. Section~\ref{sec:family} proves the simultaneous
image theorems. Its use of Section~\ref{sec:6} is confined to
the unconditional Lemma~\ref{lem:form6}. Only the uniform small
pole assertion at degree six uses part (ii).

\section{A single prime controlling all division fields}
\label{sec:mod8}
Let $E/\mathbb Q$ admit a rational cyclic isogeny of degree eight.
For an odd prime $q$ write $d_q=\max(0,-v_q(j(E)))$, with $d_q=0$
when $j(E)=0$. Put $K_n=\mathbb Q(E[n])$ and $n_{q'}=n/q^{v_q(n)}$.
We ask for a prime independent of $n$ at which ramification alone
controls every nonabelian quotient.

Call $q$ suitable for $\ell$ if $d_q>0$ and $\ell\nmid d_q$. A
simultaneous prime is one suitable for every prime $\ell\ge5$.

\begin{theorem}\label{thm:mod8}
Unconditionally, for every $n$ prime to six,
$\operatorname{Gal}(K_n/\mathbb Q)=\mathrm{GL}_2(\mathbb Z/n\mathbb Z)$.
For every prime $\ell\ge5$ there are two distinct odd primes $q$
with $d_q>0$ and $\ell\nmid d_q$, except for the four invariants
\[
 \frac{2048}{3},\qquad \frac{28756228}{3},\qquad
 \frac{207646}{6561},\qquad \frac{3065617154}{9}.
\]
For each exception $q=3$ works simultaneously for all $\ell\ge5$.

Assume now Hypothesis~\ref{hyp:sum}(i). Outside the four exceptions there are two distinct
odd primes $q$, each of which works simultaneously for all $\ell\ge5$.
They may be chosen with $d_q\le24$ and with $d_q\le6$ for at
least one of them.

For \emph{each} such simultaneous prime separately, including $3$
in the exceptional cases, and every $(n,6)=1$, the largest subfield
of $K_n$ unramified at $q$ is
\[
                     \mathbb Q(\mu_{n_{q'}}).
\]
Let $L_q$ be the compositum of the $m$-division fields of
all elliptic curves over $\mathbb Q$ having potentially good
reduction at $q$, over all $m$ prime to $q$. Then
\[
 K_n\cap L_q=
 \begin{cases}
 \mathbb Q(\mu_n),&q\nmid n,\\
 \mathbb Q(\mu_{n_{q'}})\, C_q,&q\mid n ,
 \end{cases}
\]
where in the second case $C_q$ is the unique subfield of
$\mathbb Q(\mu_q)$ of degree $\gcd(q-1,12)$.
Both field conclusions hold unconditionally at all powers
of a fixed $\ell\ge5$ for each of the primes given for that $\ell$.
\end{theorem}

\subsection{The four linear forms}
\begin{proposition}[The four linear forms]\label{r6:poles}
For a rational cyclic $8$-isogeny the assertions on the number
and orders of poles in Theorem~\ref{thm:mod8} hold, with
Hypothesis~\ref{hyp:sum}(i) needed only for simultaneous witnesses
outside the four exceptional invariants.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{r6:poles}]
Take the chain of three $2$-isogenies associated to the given cyclic
subgroup. At each interior vertex the reverse and forward kernels
are distinct rational points of order two. The first interior curve
is therefore a quadratic twist of
$y^2=x(x-1)(x-\lambda)$, with the forward point at zero and the
reverse point at one. For a model $y^2=x(x^2+ux+v)$ the quotient by
$(0,0)$ has coefficients $-2u,u^2-4v$ in the corresponding model,
as follows from the map $(x,y)\mapsto(x+u+v/x,y(1-v/x^2))$.
Its other two points of order two are rational precisely when $v$
is a square. The second interior vertex thus forces
$\lambda=t^2$, $t=a/b$ in lowest terms. Taking the reverse quotient,
now with $u=2-\lambda$, $v=1-\lambda$, gives
\[
 j(E)=\frac{16(t^4-16t^2+16)^3}{(1-t^2)t^8}
 =\frac{16(a^4-16a^2b^2+16b^4)^3}
 {a^8b^2(b-a)(b+a)} .
\]
Quadratic twisting does not change the formula or the kernel test.
The four nonzero integers $a,b,a+b,a-b$ have pairwise disjoint odd
prime supports. Substitution in the numerator shows that at each
odd prime of one of these forms the pole order is its valuation
times $8,2,1,1$, respectively.

Every three of these forms satisfy a linear relation with coefficients
of absolute value one or two. With $c=a+b$ and $d=a-b$, these are
$a+b=c$, $a-b=d$, $c+d=2a$ and $c-d=2b$. After changing signs,
moving terms and dividing out the common power of two we obtain a
primitive positive sum, with all odd valuations unchanged.

Fix an odd prime $\ell\ge5$. If three forms have all odd valuations
divisible by $\ell$, the normalized sum, with its even term singled
out, reads
\[
              X^\ell+Y^\ell=2^r Z^\ell,\qquad r\ge1,
\]
with signed odd pairwise coprime $X,Y,Z$. Here $r$ is the full valuation at two.
Write $r=k\ell+s$ with $0\le s<\ell$ and put $Z'=2^kZ$.
The three bases $X,Y,Z'$ remain pairwise coprime. For $s=0$
Fermat's last theorem excludes the resulting equation, and for
$2\le s<\ell$ use Ribet's theorem~\cite[Theorem~3]{R},
moving the even term to the left with base $-Z'$. For $s=1$,
$X^\ell,(Z')^\ell,Y^\ell$ form an arithmetic progression
of nonzero coprime powers. Darmon--Merel~\cite{DM} gives
constancy, whence $X=Y=Z'=\pm1$ by primitivity. In particular
$k=0$, $r=1$, and the normalized sum is $1+1=2$.
Thus all three forms are signed powers of two. Under Hypothesis~\ref{hyp:sum}(i) the identical conclusion follows whenever
three forms have no odd prime of order one, two or three.

If $a,b$ are among these three forms, the smaller absolute value
is one by coprimality. Both cannot be one because $a\ne\pm b$.
Thus the third form is odd and has absolute value one, forcing
the larger absolute value to be two. If $b,a+b,a-b$ are the
three forms and $b$ is even, then $|a+b|=|a-b|=1$, impossible.
Otherwise $|b|=1$ and $|a\pm b|$ are powers of two differing by
two, so $|a|=3$. Interchanging $a,b$ gives the last case.
Substituting $|t|=2,1/2,3,1/3$ gives exactly the four displayed
values. These parameters do give cyclic chains by choosing a
forward kernel at the second interior vertex distinct from the
reverse kernel. A chain of degree-two isogenies with no immediate
reversal has cyclic composite kernel, since otherwise the composite
would kill the entire initial two-torsion, whose image after each
step is the reverse kernel. Outside these cases two different forms
supply witnesses. At most one has weight eight, proving the bounds.
For the four exceptions themselves the displayed fractions are
reduced and their denominators are $3,3,3^8,3^2$. This confirms
directly that $3$ works and that no second odd prime works.
\end{proof}

\begin{remark}[A finite exceptional set]
Rational $abc$ gives a variant with an unspecified finite exceptional
set in place of the spectral assumption. For a primitive positive
sum $A+B=C$ fourth-full away from two, its radical is at most
$2C^{3/4}$. Taking $\epsilon<1/3$ bounds $C$. Each normalized sum
for three of our forms determines finitely many $t$, since a ratio
of two distinct forms is a nonconstant fractional linear function.
\end{remark}

\section{Inertia and field intersections}\label{sec:inertia}
The arguments in this section apply to any $E/\mathbb Q$ with the
specified poles and irreducible residual representations. In the
degree-eight case irreducibility for $\ell\ge5$ follows from the
degree restriction in the introduction. A stable line in $E[\ell]$
would be the kernel of an isogeny defined over $\mathbb Q$.

\subsection{A local argument including the residue characteristic}
Here $q$ may also be two, with $d_2$ given by the same formula.
\begin{lemma}[A primitive inertia element]\label{r6:inertia}
Suppose $d_q>0$ and $\ell\ge5$ does not divide $d_q$. On the
$\ell$-adic Tate module the inertia image at $q$ contains a
unipotent matrix with upper entry an $\ell$-adic unit in a suitable
basis.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r6:inertia}]
Tate uniformization gives a Tate parameter
$u\in\mathbb Q_q$ with $v_q(u)=d_q$ and a possible quadratic
twist. For the untwisted curve the torsion is obtained from roots
of unity and compatible roots of $u$ by Tate's theorem~\cite[Chapter~V]{Tate}. Work over
$M=\mathbb Q_q^{\rm nr}(\mu_{\ell^\infty})$.
When $q\ne\ell$ this is the maximal unramified extension and
its value group excludes an $\ell$th root of $u$.
When $q=\ell$ the extension $M/\mathbb Q_\ell$ is abelian.
Every field generated over $\mathbb Q_\ell$ by an $\ell$th root
of $u$ has degree $\ell$ by the valuation and cannot be Galois,
since it would contain $\mu_\ell$ of degree $\ell-1$. Thus also
in this case $u$ has no $\ell$th root in $M$. Inertia fixing
$M$ therefore acts nontrivially on the first root, with cyclotomic
character one. In the Tate basis the element has the form
\[
   \varepsilon\begin{pmatrix}1&z\\0&1\end{pmatrix},
   \qquad \varepsilon\in\{1,-1\},\qquad z\in\mathbb Z_\ell^\times.
\]
Here $z$ modulo $\ell$ records the action on $u^{1/\ell}$.
Squaring removes the sign and replaces $z$ by the unit $2z$.
In particular, the argument for $q=\ell$ does not require
the valuation of $u$ to remain indivisible by $\ell$ after adjoining
the $\ell$-power roots of unity.
\end{proof}

\subsection{Normal closure and intersection}
\begin{proposition}[Normal generation and the cyclotomic reduction]\label{r6:normal}
Let $n$ be prime to six. For each prime $\ell\mid n$ suppose
$E[\ell]$ is irreducible and there is a prime $q$ with $d_q>0$ and
$\ell\nmid d_q$. Then the image modulo $n$ is full. If a single
odd $q$ works for all $\ell\mid n$, the largest subfield unramified
at $q$ is $\mathbb Q(\mu_{n_{q'}})$, and~\eqref{eq:reduce} holds.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{r6:normal}]
By irreducibility a conjugate of the transvection in Lemma~\ref{r6:inertia} has a
different fixed line modulo $\ell$. At every power $\ell^r$ the
two fixed primitive vectors form a basis. In that basis powers of
the transvections give both elementary root subgroups, generating
$\mathrm{SL}_2(\mathbb Z/\ell^r\mathbb Z)$ by elimination.
Indeed a primitive first column has a unit entry over this local
ring. Row addition can make the top entry a unit and clear the
bottom entry. Diagonal scaling also lies in the elementary group:
if $U(x),V(x)$ denote upper and lower elementary matrices, then
$w(a)=U(a)V(-a^{-1})U(a)$ has rows $(0,a),(-a^{-1},0)$ and
$w(a)w(-1)=\operatorname{diag}(a,a^{-1})$ for every unit $a$.
A final row addition removes the upper right entry.

For each $\ell\mid n$ select one of the allowed primes and let
$N$ be the normal subgroup of the image generated by inertia at
the selected primes. If a simultaneous prime is available, use it
alone. By the preceding paragraph $[N,N]$ projects onto every
special linear factor. Indeed these groups are perfect, as taking
commutators with $\operatorname{diag}(2,1/2)$ generates both
root subgroups since $3$ is a unit. Their only nonabelian simple
quotients are $\mathrm{PSL}_2(\mathbb F_\ell)$ by the congruence
kernel and simplicity modulo the center. Their orders are distinct.
Hence Goursat's lemma, applied successively, makes $[N,N]$ the
entire product of the special linear groups.
More explicitly, a proper subdirect product of two finite groups
forces a common nontrivial quotient, hence a common simple quotient.
A simple nonabelian quotient of a direct product comes from one
factor, since images of different factors commute and are normal.
In each factor the kernel of reduction is an $\ell$-group, hence
has trivial image in a nonabelian simple quotient. The center of
the reduced group also maps to the identity. Perfectness rules out
any abelian simple quotient. These observations justify the induction
when more than two primes divide $n$. The determinant is
surjective by the Weil pairing, giving the unconditional full image.

For one selected prime the fixed field of $N$ is the largest subfield
unramified at all primes above $q$.
Indeed, for a not necessarily normal subgroup $U$ of the Galois
group, the ramification indices in its fixed field are the orbit
sizes of inertia on the cosets of $U$. All of them are one precisely
when $U$ contains every conjugate of inertia. It lies in the cyclotomic field
by the special linear inclusion. The $q$-power cyclotomic part is
totally ramified and the other part is unramified at $q$, giving the
formula. On prime-to-$q$ torsion the
inertia image of a potentially good elliptic curve has order dividing
$24$. To see this, pass to a finite Galois extension giving good
reduction. Inertia acts on the good special fibre by automorphisms
fixing the origin, and specialization identifies its action on
prime-to-$q$ torsion with the original one. The automorphism group
has order dividing $24$~\cite[Chapter~III, \S10 and Appendix~A]{AEC}.
The quotient for $K_n\cap L_q$ is Galois. For every
$\ell\mid n$ the primitive transvection already constructed
is the projection of an inertia element in $\operatorname{Gal}(K_n/\mathbb Q)$.
Its twenty-fourth power still projects to a primitive
transvection and acts trivially on the intersection, since
every element of inertia on $L_q$ has order dividing $24$.
Indeed this holds on each constituent field and hence on their
compositum. The normal closure argument above, applied to the
kernel of the restriction to the intersection, gives
\begin{equation}\label{eq:reduce}
       K_n\cap L_q=\mathbb Q(\mu_n)\cap L_q .
\end{equation}
This also applies when $q\mid n$, by the local argument at
$q=\ell$. The Weil pairing on $y^2=x^3-x$, good at every
odd $q$, puts $\mathbb Q(\mu_{n_{q'}})$ in $L_q$.
This finishes the case $q\nmid n$.
\end{proof}

\subsection{The abelian part at the residue characteristic}
For $q\ge5$ write $\mathbb Q(\mu_{q'})$ for the union of the
cyclotomic fields of conductors prime to $q$. Let $C_q$ be the
subfield of $\mathbb Q(\mu_q)$ of degree $\gcd(q-1,12)$.
We will prove the following statement independently of $E$.

\begin{proposition}\label{prop:abelian}
For $q\ge5$ the maximal abelian subextension of $L_q/\mathbb Q$ is
\[
              L_q\cap\mathbb Q^{\rm ab}
                     =\mathbb Q(\mu_{q'})\, C_q .
\]
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:abelian}]
In residue characteristic at least five the automorphisms of an
elliptic curve fixing its origin have order dividing $4$ or $6$,
according to its invariant. Consequently the inertia on $L_q$
has exponent dividing $12$. By Kronecker--Weber any finite
abelian subfield lies in $\mathbb Q(\mu_{m q^a})$, $(m,q)=1$.
For $a\ge1$ inertia at $q$ in that cyclotomic field is the
entire cyclic factor $(\mathbb Z/q^a\mathbb Z)^\times$.
A quotient of exponent dividing $12$ kills its $q$-part and has
order dividing $\gcd(q-1,12)$. This gives the upper inclusion.
The prime-to-$q$ part of the lower inclusion follows from the
Weil pairing as above. To obtain $C_q$ it suffices to realize
the quadratic subfield and, when present, the cubic and quartic
subfields of $\mathbb Q(\mu_q)$.

\smallskip\noindent\emph{Quadratic and cubic fields.}
In fact every quadratic field lies in $L_q$. Take a curve good
at $q$ and its twist by the corresponding character. Both have
potentially good reduction. On their $3$-torsion the actions
differ by that character, so the compositum of the two division
fields contains its field. For $3\mid q-1$ let $g(x)$ be the
minimal polynomial of a generator of the cyclic cubic subfield
of $\mathbb Q(\mu_q)$. Then $A:y^2=g(x)$ has that field as its
$2$-division field. Its inertia at $q$ has order three by total
ramification. A pole of $j(A)$ would give, on $A[2]$, unipotent
inertia of order at most two by the Tate description, since the
quadratic sign disappears. Thus $A$ has potentially good reduction
at $q$, as required.

\smallskip\noindent\emph{The quartic field.}
Let $q\equiv1\bmod4$ and choose $p=5$ unless $q=5$, in which case
choose $p=13$. We give the details of the modular curve argument,
using the standard modular interpretation, genus formula and
diamond operators of~\cite{DS}. For these two $p$ the cover
$X_1(p)\to X_0(p)$ of compact coarse modular curves has group
$\mathbb F_p^\times/\{\pm1\}$, acting by changing a generator.
The Legendre symbol descends to this group. Let $Y\to X_0(p)$
be the degree-two cover corresponding to this character.
It is unramified at both cusps, since the widths on the two
modular curves are the same, $1$ and $p$. One cusp has a
rational lift even on $X_1(p)$. For example the Tate curve with
parameter $w^p$ over $\mathbb Q((w))$, marked by the class of
$w$, has a point of exact order $p$. Properness extends this
point of the modular curve over $\mathbb Q[[w]]$, and the pole
of $j$ places its specialization at a cusp.

The genus of $X_0(p)$ is
$1+(p+1)/12-2/4-e_3/3-2/2=0$, where $e_3=0,2$ for $p=5,13$
respectively. The rational cusp thus identifies the base with
a projective line. Away from the cusps ramification can arise
only from extra automorphisms of the marked curve. At $j=0$
the stabilizer modulo sign has order dividing three and maps
trivially under the quadratic character. At $j=1728$ take the
automorphism $[i]$ of $y^2=x^3-x$. Its square is $[-1]$ and
its determinant on $p$-torsion is one. Thus it has two distinct
eigenlines over $\mathbb F_p$ with eigenvalues of order four.
Precisely those two subgroups are fixed by the extra automorphism.
Each eigenvalue is a nonsquare since $p\equiv5\bmod8$, so these
two points are exactly the branch locus of $Y$. They are defined
over $\mathbb Q(i)$ and exchanged by conjugation, which takes
$[i]$ to $[-i]$. They represent distinct points since all
automorphisms of this curve preserve both lines.

Send the cusp with rational lift to infinity. A rational affine
change of the base coordinate $x$ then sends the branch pair
to $i,-i$. A quadratic extension of $\mathbb Q(x)$ branched
there and nowhere else is given by $y^2=c(x^2+1)$ up to a
square in $\mathbb Q(x)$, by factoring its defining rational
function. The rational lift at infinity makes $c$ a rational
square. Thus $Y$ has equation $y^2=x^2+1$ in suitable coordinates.
The conic $x^2+1=q z^2$ has a rational point, since
$q=a^2+b^2$ gives $(x,z)=(a/b,1/b)$. Lines through this point
supply infinitely many rational values of $x$, so we can avoid
the cusps and the fibres over $0,1728$ of the $j$-map.

Such a base point gives a rational elliptic curve $A$ with
a stable cyclic subgroup of order $p$. Indeed for any rational
model with the indicated invariant, Galois conjugation can
change the subgroup only by an automorphism of that model
over $\overline{\mathbb Q}$. Both automorphisms $\pm1$ fix
every subgroup. Let $\chi:G_{\mathbb Q}\to\mathbb F_p^\times$ be the
action on that generator. The fibre of $Y$ records its square
class, so $\chi^{(p-1)/2}$ cuts out $\mathbb Q(\sqrt q)$.
This quadratic character ramifies at $q$. If $j(A)$ had a
pole there, inertia on $A[p]$ would have both eigenvalues in
$\{\pm1\}$ by Tate uniformization and $p\ne q$. Both signs
are squares modulo $p$, a contradiction. Thus $A$ has potentially
good reduction at $q$, and the field of the quartic character
$\chi^{(p-1)/4}$ lies in $L_q$. Identify the fourth roots of
unity in $\mathbb F_p^\times$ with the complex fourth roots.
The character of the cyclic quartic subfield of $\mathbb Q(\mu_q)$
has the same square, by the quadratic subfield formula for the
prime cyclotomic field. Their quotient is at most quadratic.
Since all quadratic fields lie in $L_q$, the desired quartic
field does also. This proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mod8}]
Proposition~\ref{r6:poles} supplies the witnesses, and a stable
residual line would give a rational cyclic isogeny of degree
$8\ell$. The degree list therefore gives irreducibility.
Proposition~\ref{r6:normal} gives the image, the unramified field
and the intersection when $q\nmid n$.
For $q\mid n$ we have $q\ge5$. Applying
Proposition~\ref{prop:abelian} to~\eqref{eq:reduce}, or using
its upper bound at the single conductor $n$ and its lower
inclusion for $C_q$, proves the remaining intersection equality
of Theorem~\ref{thm:mod8}.
\end{proof}

\section{Simultaneous images for several curves}\label{sec:family}
Two poles per curve allow a different choice in each residue
characteristic. This avoids imposing any coprimality condition
between the torsion level and the product of the pole primes.

\begin{theorem}\label{thm:family}
Let $E_1,\ldots,E_r$ be elliptic curves over $\mathbb Q$ with
irreducible residual representations at every prime $\ell\ge5$.
Suppose that for each $i$ there are two distinct primes $q_i,q'_i$
at which $j(E_i)$ has pole orders with prime factors only in
$\{2,3\}$, whereas $j(E_j)$ is integral at both for every $j\ne i$.
For $n$ prime to six put $R_n=\mathbb Z/n\mathbb Z$. Then
\[
 \operatorname{Gal}\left(\mathbb Q(E_1[n],\ldots,E_r[n])/\mathbb Q\right)
 =\left\{(g_i)\in\mathrm{GL}_2(R_n)^r:
 \det g_1=\cdots=\det g_r\right\}
\]
in the natural action. In particular the division fields at level $n$
are jointly linearly disjoint over $\mathbb Q(\mu_n)$.
For each positive integer $r$ there exist infinitely many such
families of curves admitting rational cyclic $8$-isogenies.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:family}]
Fix $\ell^k$ exactly dividing $n$ and project the simultaneous image
onto the $\ell^k$ coordinates of all $r$ curves. For the $i$th curve
choose one of its two primes, say $q$, different from $\ell$. Inertia
at $q$ supplies a primitive transvection on $E_i[\ell^k]$. For
$j\ne i$, integrality of $j(E_j)$ implies potentially good reduction
at $q$~\cite[Chapter~VII, \S5]{AEC}. The action on each other
$\ell^k$-torsion group therefore has order dividing $24$. Raising the
chosen inertia element to the twenty-fourth power gives a
transvection supported entirely on coordinate $i$, still primitive
because $\ell\ge5$. Conjugation in the projected group gives a
second transvection supported there with a distinct residual fixed
line. The elementary subgroup argument of Section~\ref{sec:inertia}
now supplies the full special linear group on that coordinate.
Doing this for every $i$ yields their product.

Let $G$ be the joint image at level $n$. By the Weil pairing all
determinants agree. Thus its commutator subgroup is contained in
$\prod_{\ell^k\parallel n}\mathrm{SL}_2(\mathbb Z/\ell^k\mathbb Z)^r$.
By perfectness and the preceding paragraph it projects onto
each block indexed by $\ell$. Distinct blocks have no common
simple quotient, so the argument of Section~\ref{sec:inertia}
makes this inclusion an equality. The common determinant is
surjective. Its kernel is precisely the displayed product, which
gives both the asserted image and linear disjointness over the
cyclotomic field.

For existence take $2r$ distinct primes $q_i,q_i'$ at least five.
For each $i$ choose a positive integer $t_i>1$ satisfying
\[
 \begin{aligned}
 t_i&\equiv q_i\pmod{q_i^2},&
 t_i&\equiv 1+q_i'\pmod{(q_i')^2},\\
 t_i&\equiv 2\pmod{q_jq_j'} &&(j\ne i).
 \end{aligned}
\]
The Chinese remainder theorem gives infinitely many choices.
Apply the degree-eight construction of Section~\ref{sec:mod8}
with $a=t_i$, $b=1$. The pole orders at $q_i,q_i'$ are exactly
$8,1$, respectively. Each other parameter is congruent to $2$
there, so its four denominator forms are units. Irreducibility
holds by the isogeny-degree argument. Infinitely many choices
give infinitely many invariants, since the modular function is
nonconstant with finite fibres.
\end{proof}

\begin{remark}
The equality at every finite level passes to the inverse limit by
compactness. In particular, any prescribed finite number of these
towers can have independent special linear factors over the common
field generated by roots of unity of orders prime to six. No
classification of fourth-full sums enters the construction.
\end{remark}

\subsection{One separating prime for each pair}
In Theorem~\ref{thm:family} inertia acted on just one coordinate
after raising to a suitable power. A prime may instead occur in
the denominators of many curves. What matters is which pairs can
be distinguished. We first treat the residue characteristic.

\begin{lemma}\label{lem:raypole}
Let $p\ge5$ be prime. Suppose $A,B$ over $\mathbb Q_p$ satisfy
$v_p(j(A))=-m<0$, $p\nmid m$, and $j(B)$ is integral.
Assume there is a finite extension of absolute ramification
index $e<p-1$ over which $A$ has split multiplicative reduction,
$B$ has good reduction and all quadratic characters of
$G_{\mathbb Q_p}$ become trivial. Then $A[p]$ and $B[p]$
cannot be isomorphic up to quadratic twist. This extension
exists automatically for $p\ge11$, or for any $p\ge5$ if $B$
already has good reduction.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:raypole}]
Over the indicated field $F$ a putative isomorphism identifies
$B[p]$ with an extension
\[
 0\longrightarrow\mu_p\longrightarrow A[p]
 \longrightarrow \mathbb Z/p\mathbb Z\longrightarrow0 .
\]
The fibre over $1$ is represented by extracting a $p$th root
of the Tate parameter $u$. Its valuation in $F$, normalized to
have value group $\mathbb Z$, is $em$, nonzero modulo $p$.
Good reduction supplies a finite flat model for $B[p]$ over
$\mathcal O_F$. By Raynaud's full faithfulness and flatness
theorem~\cite[Theorem~3.3.3 and Corollary~3.3.6]{Ray},
the map to the constant group extends and its kernel and
cokernel are finite flat. The cokernel is trivial by its
generic fibre, and the kernel is the unique model $\mu_p$.
The extended map is faithfully flat. In fact each fibre
over a section of the constant group is open and closed in the
finite flat source, hence finite flat of rank $p$ by its generic
fibre. Translation by the extended kernel makes the fibre over
$1$ a $\mu_p$-torsor over $\mathcal O_F$. The flat Kummer sequence identifies these torsors
with $\mathcal O_F^\times/\mathcal O_F^{\times p}$ since the
local ring has trivial Picard group. Their generic classes
have valuation zero modulo $p$, a contradiction.

Here are the ramification details. Use a short integral model
$y^2=x^3+ax+b$ for $B$, with discriminant of valuation $v$.
Integrality of $j$ gives $3v_p(a)\ge v$, and the discriminant
formula gives $2v_p(b)\ge v$. At least one is an equality.
Scaling by an element of valuation $v/12$ therefore gives
integral coefficients and unit discriminant. The reduced
denominator of $v/12$ belongs to $\{1,2,3,4,6\}$. Its least
common multiple with two is at most six. Adjoin a root of $p$
of that order and the unramified quadratic extension. This
kills every quadratic character by the square classes of
$\mathbb Q_p^\times$, hence also the Tate twist of $A$.
For $p\ge11$ the index is small enough. If $B$ has good reduction
one can start with $v=0$, so index two suffices.
\end{proof}

\begin{theorem}[Pairwise separation]\label{thm:pair}
Let $n$ be prime to six. For each $\ell\mid n$ suppose the individual
images of $E_1,\ldots,E_r$ on $\ell^{v_\ell(n)}$-torsion
contain the special linear group. Then the common-determinant
equality of Theorem~\ref{thm:family} holds if and only if, for
each such $\ell$, no two residual modules are isomorphic up to
a quadratic twist, including the trivial twist.

A sufficient local condition is as follows.
For each pair and each $\ell\mid n$, in either order choose
a prime $q$ where one curve has a pole of order prime to $\ell$
and the other has integral $j$. If $q=\ell$, require also the
extension in Lemma~\ref{lem:raypole}. The choices can vary
with the pair and with $\ell$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:pair}]
Write $G$ for the joint image and $D=[G,G]$. It is contained
in the product of the special linear groups and projects onto
each by perfectness. For such a factor the only simple quotient is
$\mathrm{PSL}_2(\mathbb F_\ell)$, and every map onto that simple
group is the natural reduction followed by an automorphism.
Indeed the congruence kernel and the centre are killed as in
Section~\ref{sec:inertia}. If $D$ is proper, adjoin its coordinates
successively, stopping at the first proper subdirect product.
Goursat's lemma yields a nontrivial common quotient of the last
factor and the preceding product. Pass to a simple quotient.
The preceding product maps through a single factor, and the
orders of the simple groups identify the same $\ell$ on both sides.
Consequently the image of $D$ on a pair of projective residual
coordinates is a graph of an automorphism of
$H=\mathrm{PSL}_2(\mathbb F_\ell)$.

For clarity, every such automorphism is conjugation by an
element of $\mathrm{PGL}_2(\mathbb F_\ell)$. The Sylow
$\ell$-subgroups of $H$ correspond to the points of the
projective line. The translations fixing infinity form one of
them, with normalizer the stabilizer of infinity, and the other
groups are its conjugates. An automorphism therefore induces
a permutation $\sigma$ of this line intertwining the two
faithful actions. Compose it with a projective transformation
to fix $\infty,0,1$. It must then normalize the translation
group. Since $\ell$ is prime and translation by one must go
to translation by one, this permutation is the identity.
This proves the assertion.

Change one basis so that the two projective actions agree on
$D$. As $D$ is normal, for every $g\in G$ the two projective
images of $g$ induce the same conjugation on $H$. The centralizer
of $H$ in the projective linear group is trivial, since it fixes
the unique fixed point of every translation subgroup. Thus the
projective images agree on $G$. Lifting to matrices gives a
scalar character between the two actions. Its square is one by
the common determinant. This is the excluded twist. Hence $D$
is the full product, and surjectivity of the common determinant
concludes the argument. Conversely a twist relation would force
a graph in the two projective images, incompatible with the full
product of the special linear groups.

Finally, when $q\ne\ell$, the projective inertia at the first
curve contains an element of order $\ell$ by Tate uniformization,
whereas at the second curve its order divides $24$.
When $q=\ell$, Lemma~\ref{lem:raypole} rules out even a local
quadratic twist relation. This proves the stated criterion.
\end{proof}

\begin{corollary}[Intersections for a joint image]\label{cor:jointfield}
Suppose the image at level $n$, prime to six, is the full
common-determinant group on a nonempty finite tuple. Write $K$
for the joint field. For odd $q$ remove from the tuple every
curve with a pole of positive order coprime to $n$ at $q$.
Let $K_0$ be the compositum of the remaining $n$-division fields
and $\mathbb Q(\mu_n)$. Then
\[
                  K\cap L_q=K_0\cap L_q .
\]
In particular if all curves were removed, the intersection
formula of Theorem~\ref{thm:mod8} holds for $K$. If $q\nmid n$
and the remaining curves have integral $j$ at $q$, the
intersection equals $K_0$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:jointfield}]
Let $N=\operatorname{Gal}(K/(K\cap L_q))$. By the argument
for~\eqref{eq:reduce}, the projection of $N$ on every removed
coordinate at $\ell^k\parallel n$ contains its special linear
group $S$. The full joint image contains $S$ supported on this
coordinate alone. For $s,t\in S$ take a lift of $s$ to $N$ and
commute it with the supported copy of $t$. Normality gives an
element of $N$ supported there with entry $[s,t]$. Perfectness
puts the entire supported $S$ in $N$. These groups generate the
kernel of restriction to $K_0$, giving the equality. The last two
cases follow from Proposition~\ref{prop:abelian} when $q\mid n$
and from the definition of $L_q$ and the Weil pairing otherwise.
\end{proof}

\begin{corollary}[A logarithmic number of primes]\label{cor:bits}
Let $r\ge2$ and $k=\lceil\log_2 r\rceil$. Prescribe any $k$
distinct primes other than $3$. There are infinitely many
$r$-tuples of rational elliptic curves with cyclic $8$-isogenies
whose joint image has the full common-determinant form at
every level prime to six, certified for all pairs by these
same $k$ primes. Any prescribed $r$ distinct binary words of
length $k$ occur as the pole indicators. This number of primes
is minimal for a test using only distinct binary pole indicators.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:bits}]
For each word use the reverse quotient of Section~\ref{sec:mod8}
with $t>1$ integral, choosing the untwisted equation
\[
 E_t:\quad y^2=x(x^2-2(2-t^2)x+t^4),\qquad
 \Delta=256t^8(1-t^2).
\]
At each prescribed odd $q$ take $t\equiv q\bmod q^2$
at a one and $t\equiv2\bmod q$ at a zero. These choices give a
pole of order eight and good reduction respectively, including
at $5$ and $7$. Lemma~\ref{lem:raypole} therefore applies even if
$q=\ell$. If two is prescribed, take $t\equiv17\bmod32$ for a
one and $t\equiv3\bmod8$ for a zero. The numerator of $j$ has
valuation four and $v_2(1-t^2)$ equals five and three,
respectively. Thus $v_2(j)$ equals $-1$ or $1$, and the
residual characteristic $\ell$ is always different from two.
All congruences are compatible by the Chinese remainder theorem.
Any two words differ at a suitable prime. The exclusion of three
is intrinsic to this test since one of $a,b,a+b,a-b$ always
vanishes modulo three.
Theorem~\ref{thm:mod8} supplies the individual images.
Apply Theorem~\ref{thm:pair} and vary the parameters through
their arithmetic progressions. The final assertion follows
from the $2^k$ possible words. It says nothing about the number
of additional primes in the conductors.
\end{proof}

\begin{corollary}[A single infinite family]\label{cor:countable}
There exists a sequence of rational elliptic curves with
cyclic $8$-isogenies whose entire prime-to-six image is the
countable product with common determinant. More precisely, writing
$R=\prod_{\ell\ge5}\mathbb Z_\ell$, the image in
$\prod_{i\ge1}\mathrm{GL}_2(R)$ consists of all tuples with
a common determinant in $R^\times$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:countable}]
After choosing the first $m$ curves take a prime $q\ge11$
outside the finite union of their pole sets. Choose the next
integer parameter $t>1$ with $t\equiv q\bmod q^2$. This one
prime distinguishes the new curve from every predecessor at
every level prime to six. By the pairwise criterion all finite
projections have the asserted form. The image is compact, and
a tuple outside it would already be separated by finitely many
coordinates at finite levels. This proves the equality.
\end{proof}

\subsection{One family at two isogeny degrees}\label{sec:density}
We construct a single set containing almost every integer parameter
in each of two families. It also contains almost every reduced
fraction with any fixed denominator. Write $z=t/u>1$ with
$t,u$ coprime positive integers. Use the two equations
\[
\begin{aligned}
 E^{(8)}_z&:\quad y^2=x\big(x^2-2(2-z^2)x+z^4\big),\\
 E^{(6)}_z&:\quad y^2+(1-z)xy-(z+z^2)y=x^3-(z+z^2)x^2 .
\end{aligned}
\]
The first is the preceding $E_z$. The second has a point of
order six, as verified by Lemma~\ref{lem:form6}.
Only its elementary formulas will be used here.

\begin{theorem}[Simultaneous images in two rational families]\label{dense}
Let $\mathcal P$ consist of the triples $P=(i,t,u)$ with
$i\in\{6,8\}$ and $t>u\ge1$, $\gcd(t,u)=1$. Put
$H(P)=tu^6$. There exists one effectively decidable
$\mathcal T\subset\mathcal P$ such that
\begin{equation}\label{eq:weighted}
 \#\{P\in\mathcal P\setminus\mathcal T:H(P)\le X\}
       \ll_\epsilon X^{2/3+\epsilon}\qquad(\epsilon>0).
\end{equation}
Write $R=\prod_{\ell\ge5}\mathbb Z_\ell$.
For any choice of a quadratic twist $E'_P$ of $E^{(i)}_{t/u}$
at every $P\in\mathcal T$, the joint prime-to-six image is
\[
 \left\{(g_P)_{P\in\mathcal T}\in
       \prod_{P\in\mathcal T}\mathrm{GL}_2(R):
       \det(g_P)=\det(g_{P'})\text{ for all }P,P'\right\}.
\]
In particular the same set works on the two integral slices
$u=1$, with at most $O_\epsilon(X^{2/3+\epsilon})$ deletions
in total up to $t=X$. Every subfamily inherits the image equality.
\end{theorem}

\subsubsection*{Local separation}
Define
\[
 F_8(t,u)=ut(t-u)(t+u),\qquad
 F_6(t,u)=ut(t+u)(9t+u),\qquad F(P)=F_i(t,u).
\]
\begin{lemma}[Bad primes of the two models]\label{r6:bad}
At $q\ge5$ the untwisted model has good reduction if $q\nmid F(P)$.
Otherwise its $j$-invariant has a pole with the weights specified below.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r6:bad}]
For $q\ge5$, a prime dividing $F(P)$ occurs in just one
factor, since the determinants of any two of the corresponding
linear forms have no prime factors outside $2,3$. The pole
orders are the valuations multiplied in the displayed order
by $2,8,1,1$ for $i=8$ and $2,6,3,1$ for $i=6$, by the invariant
formulas in Sections~\ref{sec:mod8} and~\ref{sec:6}. If
$q\nmid F(P)$, then $u$ is a unit and the displayed equation
has good reduction, by its discriminant.
\end{proof}

Call two distinct indices \emph{separated} if some $q\ge5$
satisfies $1\le v_q(F(P))\le4$ and $q\nmid F(P')$, or the
same conditions with $P,P'$ interchanged.
\begin{lemma}[Sufficient separation]\label{r6:separated}
Any pairwise separated family containing $P_0=(8,2,1)$ has the
joint image asserted in Theorem~\ref{dense} for arbitrary quadratic twists.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r6:separated}]
The corresponding pole order has no prime divisor above three.
For $q=\ell$ the other curve has good reduction, so
Lemma~\ref{lem:raypole} applies. For $q\ne\ell$ the usual
inertia comparison applies. A separated pair therefore passes
the local test for every $\ell\ge5$.

We will include $P_0=(8,2,1)$, for which $F(P_0)=6$.
Separation from $P_0$ forces every other member to have at
least one such pole. In both families the residual modules are
irreducible for every $\ell\ge5$. A stable line would give a
rational cyclic isogeny of degree $i\ell$, excluded by the
degree list. Thus Section~\ref{sec:inertia} gives all individual
special linear inclusions, using Theorem~\ref{thm:mod8} for
$P_0$. A quadratic twist preserves irreducibility and all pole
orders, and it leaves the projective representations unchanged.
We may therefore apply the local tests to the original
equations even when the twists have bad reduction.
Apply Theorem~\ref{thm:pair} on finite subfamilies and Corollary~\ref{cor:countable} for passage to the limit.
\end{proof}

For positive integers define
\[
 W(n)=\frac{n}{\prod_{q\ge5,\ q\mid n}q},\qquad
 L(d)=d\prod_{q\ge5,\ q\mid d}q .
\]
\begin{lemma}[Repeated factors at fixed denominator]\label{r6:W}
For $0<\sigma<1$, the series~\eqref{series4} converges and
the uniform estimate~\eqref{cost4} holds for each model.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r6:W}]
The primes two and three retain their full exponents in $W$.
If $W(n)=d$, then $L(d)\mid n$. For every $0<\sigma<1$,
\begin{equation}\label{series4}
 \sum_{d\ge1}\frac{d^\sigma}{L(d)}<\infty .
\end{equation}
Indeed the Euler factors at two and three are geometric. At
$q\ge5$ the nonconstant part is
$q^{\sigma-2}/(1-q^{\sigma-1})$, summable over the primes.

Fix $u$, $i$, and write $n_1,n_2,n_3$ for the three factors of
$F_i(t,u)$ other than $u$. On the primitive pairs,
$W(F_i(t,u))=W(u)\prod_j W(n_j)$ by disjointness outside $2,3$.
Uniformly for $Z>u$ and $B>0$,
\begin{equation}\label{cost4}
 \#\left\{u<t\le Z:\gcd(t,u)=1,\
               \prod_{j=1}^3 W(n_j)> B\right\}
       \ll_\sigma Z B^{-\sigma}+B^2 .
\end{equation}
For $B<1$ use the trivial bound. A single $d=W(n_j)>B$
costs $\ll Z\sum_{d>B}1/L(d)\ll_\sigma ZB^{-\sigma}$:
each positive multiple of $L(d)$ up to $10Z$ occurs at most
once for this linear form. Otherwise all $d_j=W(n_j)$ are
at most $B$. Take a minimal subset with product exceeding $B$.
A choice of its entries imposes $L(d_j)\mid n_j$.
In the degree-six case the modulus for $9t+u$ can lose a
factor of at most nine on solving the congruence for $t$.
The first form $t$ is coprime to both other forms. Those two
have gcd dividing two for $i=8$ and eight for $i=6$.
Thus whenever an admissible solution exists, the congruences
give a single residue class of modulus at least
$\prod_j L(d_j)/72$ over the chosen subset.
The count is bounded by $1+72Z/\prod_j L(d_j)$.
By~\eqref{series4} the terms involving $Z$ sum to
$O_\sigma(ZB^{-\sigma})$, on inserting
$1\le B^{-\sigma}\prod_j d_j^\sigma$.
There are at most $B^2$ choices for a pair of entries.
For a triple each pair has product at most $B$, so the whole
product is at most $B^{3/2}$. Summing the bound
$B^{3/2}/(d_1d_2)$ for the third entry gives
$O(B^{3/2}\log^2(2B))=O(B^2)$.
\end{proof}

Retain initially those $P$ for which
\begin{equation}\label{eq:cut}
 t\ge2u,\qquad W(F(P))\le 8H(P)^{1/3}u^{-5}.
\end{equation}
\begin{lemma}[Initial deletion]\label{r6:delete}
The cut~\eqref{eq:cut} retains $P_0$ and excludes at most
$O_\epsilon(X^{2/3+\epsilon})$ parameters of height at most $X$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r6:delete}]
This includes $P_0$. The restriction $t\ge2u$ costs
$O(X^{2/7})$ up to $H\le X$, as $u<X^{1/7}$.
In a block $Y<H\le2Y$, use~\eqref{cost4} with
$Z=2Y/u^6$ and $B=8Y^{1/3}/(u^5 W(u))$ for the nonempty
slices. Summing gives a bound
\[
 \ll_\sigma
 Y^{1-\sigma/3}\sum_{u\ge1}\frac{W(u)^\sigma}{u^{6-5\sigma}}
       +Y^{2/3}\sum_{u\ge1}u^{-10}.
\]
The first series converges. With $h=6-5\sigma>1$, its local
nonconstant part at $q\ge5$ is
$q^{-h}/(1-q^{\sigma-h})$, and the two remaining factors
are finite. Dyadic summation and $\sigma$ close enough to one
give the desired cost of the first deletion.
\end{proof}

For $a\ge1$ put
\[
 V(a)=\frac{a}{\prod_{q\ge5,\ q^5\mid a}q}.
\]
\begin{lemma}[Reduced ratios and moments]\label{r6:ratios}
If $P=(i,t,u)$ and $P'=(j,s,v)$ are not separated and
$F(P)/F(P')=a/b$ in lowest terms, then
\begin{equation}\label{eq:ratio}
      V(a)\mid W(F(P)),\qquad V(b)\mid W(F(P')) .
\end{equation}
For $\alpha\in\{-1/3,0,1/3\}$ and $B>0$ we have
\begin{equation}\label{eq:moment}
 \sum_{a:\ V(a)\le B}a^\alpha\ll B^{1+\alpha}.
\end{equation}
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r6:ratios}]
Indeed at a shared $q\ge5$ the positive difference of the
valuations is at most the larger minus one. At a prime $q\ge5$
on just one side the exponent is at least five, and the
definition of $V$ allows the removal of one copy of that prime.
This is why $W$ can remove one copy even at high multiplicities.

Write $a=dh$ with $h$ the product of the full prime powers
at the primes removed in $V$. Then $V(a)=dh/\operatorname{rad}(h)$,
where $\operatorname{rad}(1)=1$. Dropping restrictions on $d$
and summing $d^\alpha$ first gives the upper bound
\[
 \ll B^{1+\alpha}\sum_h\frac{\operatorname{rad}(h)^{1+\alpha}}h .
\]
The Euler factors of the last sum at $q\ge5$ are
$1+q^{\alpha-4}/(1-q^{-1})$, proving convergence.
\end{proof}

Put $T_8(t,u)=t$ and $T_6(t,u)=27t+10u$. Then
\[
 F_i(t,u)=\lambda_i u\,P_i(T_i(t,u),u),\qquad
 \begin{array}{ll}
 \lambda_8=1,& P_8(T,u)=T^3-u^2T,\\
 \lambda_6=1/2187,& P_6(T,u)=T^3-219u^2T+1190u^3 .
 \end{array}
\]
The second factorization follows from
$(T-10u)(T+17u)(T-7u)$. Both cubics have zero quadratic
coefficient. For $t\ge2u$ the ratio $P_i(T,u)/T^3$ is bounded
above and below by positive absolute constants and differs
from one by $O(u^2/T^2)$.

\begin{lemma}[Spacing for two cubics]\label{r6:slopes}
Fix $i,j,u,v$ and a positive reduced ratio $a/b$. Among distinct
parameters with $t\ge2u$, $s\ge2v$, $F_i(t,u)/F_j(s,v)=a/b$ and
$T_i(t,u)\ge T_j(s,v)\in[D,2D)$, there are
$O(1+c(u^2+v^2))$ pairs, where $c=(a\lambda_j v/(b\lambda_i u))^{1/3}$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r6:slopes}]
Fix $i,j,u,v,a,b$. Orient a pair with
$T=T_i(t,u)\ge S=T_j(s,v)$, interchanging the data if necessary.
For $D\le S<2D$ the equation $F(P)/F(P')=a/b$ gives
\[
 \left|\frac TS-c\right|\ll c\,\frac{u^2+v^2}{D^2},
 \qquad c=\left(\frac{a\lambda_j v}{b\lambda_i u}\right)^{1/3}.
\]
Indeed the cube of $(T/S)/c$ is the quotient of the two
normalized cubics above. Distinct slopes $T/S$ are spaced
at least $1/(4D^2)$ apart. A fixed slope $r$ requires
\[
             P_i(rS,u)-c^3P_j(S,v)=0 .
\]
This polynomial has at most three roots unless it vanishes
identically. Different families have different vanishing
behaviour of the constant term. In the same family the leading
and linear coefficients would give $r=c$ and $u=rv$.
The definitions of $T,S$ then imply $t/u=s/v$, giving the
same index by primitivity. This is excluded. Hence there are
$O(1+c(u^2+v^2))$ pairs per dyadic interval.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{dense}]
Use the initial deletion of Lemma~\ref{r6:delete}.
Among the initially retained parameters of height at most $X$,
put $B_u=8X^{1/3}/u^5$. By~\eqref{eq:ratio} we need only
$V(a)\le B_u$ and $V(b)\le B_v$. Since $S\le37X$, summing the
bound in Lemma~\ref{r6:slopes} using the moments~\eqref{eq:moment} gives at most
\[
 \begin{aligned}
 &\ll\log(2X)\!\!\sum_{u,v\le X^{1/7}}\!
   \left(B_u B_v+(u^2+v^2)(v/u)^{1/3} B_u^{4/3} B_v^{2/3}\right)\\
 &\ll X^{2/3}\log(2X)\!\!\sum_{u,v\le X^{1/7}}\!
      \left((uv)^{-5}+(u^2+v^2)u^{-7}v^{-3}\right)
 \ll X^{2/3}\log^2(2X)
 \end{aligned}
\]
unseparated pairs. Order indices by increasing $H$, breaking
ties lexicographically in $(u,t,-i)$. Delete the later member
of every unseparated pair among the initially retained indices.
The first index $P_0$ survives. Membership requires only a finite
test against earlier indices, and~\eqref{eq:cut} can be cubed
to use integer arithmetic. The pair bound applies without any
dependence on later cutoffs and proves~\eqref{eq:weighted}.
Lemma~\ref{r6:separated} gives the image equality. Projection onto
any subfamily is surjective onto the common-determinant group, since each additional coordinate may be filled by $\operatorname{diag}(\det g,1)$ for any retained coordinate $g$.
\end{proof}

\begin{corollary}\label{cor:boxes}
For each family the retained parameters have relative density
one among primitive pairs $u<t\le T$, $u\le U$, uniformly for
$1\le U\le T^{1/9-\eta}$ with fixed $0<\eta<1/9$.
On an integral slice every progression of step $h$ in an
interval of length $Y$ in $[2,T]$ retains a proportion tending
to one if $Y/h\ge T^{2/3+\eta}$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:boxes}]
The box loses $O_\epsilon((TU^6)^{2/3+\epsilon})$ indices.
Its primitive count is $\gg TU$. Indeed in the rectangle
$t\le T,u\le U$ with integer bounds the nonprimitive count is
at most $TU\sum_{d\ge2}d^{-2}<0.65 TU$, and excluding $t\le u$
costs $O(U^2)$. Rounding the bounds has no effect on this order.
Dividing the loss by $TU$ gives
$O_\epsilon(T^{-1/3}U^3(TU^6)^\epsilon)=o(1)$ for sufficiently
small $\epsilon$. For a progression use the entire integral
loss with $\epsilon<\eta$.
\end{proof}

The restriction on the denominators is substantive. For example,
the two degree-eight parameters $t/u$ and $(t+u)/(t-u)$ have the
same prime support outside two in their four forms, even after
reduction to lowest terms. The test cannot distinguish them.
We make no density assertion in a square box of rational parameters.

\section{A sharp bound at isogeny degree six}\label{sec:6}
The four cusps have a different configuration at degree six.
A single relation between three forms will suffice, with both two
and three exempted in the primitive sum.

\begin{lemma}\label{lem:form6}
Up to quadratic twist, every elliptic curve with a rational
cyclic $6$-isogeny has the equation $E^{(6)}_t$ of
Section~\ref{sec:density} for some rational $t\notin\{0,-1,-1/9\}$.
Conversely each such equation has a point of order six.
For $t=a/b$ in lowest terms the pole weights outside $2,3$
on $a,b,a+b,9a+b$ are $6,2,3,1$, respectively.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:form6}]
Twist to make a generator of the subgroup rational, using
$(\mathbb Z/6\mathbb Z)^\times=\{\pm1\}$. Put it at $(0,0)$
with horizontal tangent. In this equation $a_6=a_4=0$ and
$a_3a_2\ne0$ because the point has order neither two nor three.
Scaling to make $a_2=a_3$ yields the Tate normal form
\[
 y^2+(1-t)xy-hy=x^3-hx^2 .
\]
The double and triple are $(h,ht)$ and $(t,h-t)$.
The triple has order two exactly when $h=t+t^2$.
Here the coefficient of the tangent at the doubled point is not
needed. The line through $(0,0)$ and $(h,ht)$ is $y=tx$,
whose third intersection has abscissa $t$. Negation gives
$(t,h-t)$ and the two-torsion test is $h-t-t^2=0$. Substitution
gives $c_4=(3t+1)(3t^3+3t^2+9t+1)$ and
$\Delta=t^6(t+1)^3(9t+1)$, hence
\[
 j(E)=\frac{((3t+1)(3t^3+3t^2+9t+1))^3}
                  {t^6(t+1)^3(9t+1)} .
\]
With $t=a/b$ in lowest terms, the forms $a,b,c=a+b,d=9a+b$
have disjoint prime supports outside $2,3$. By substitution their
pole weights there are $6,2,3,1$ respectively.
The discriminant vanishes exactly at the excluded parameters.
Conversely for all remaining parameters $(0,0)$ has a nonzero
triple of order two and is itself of order greater than two,
so it has order six.
\end{proof}

\begin{corollary}\label{cor:mod6}
Assume Hypothesis~\ref{hyp:sum}(ii).
Let $E/\mathbb Q$ admit a rational cyclic $6$-isogeny and have
$j(E)\notin\{0,54000\}$. There is a single $q\ge5$ for which
both field conclusions of Theorem~\ref{thm:mod8} hold at all the
indicated levels, and the image is full away from six.
One may choose $d_q\in\{1,2,3,4,6,9\}$ except at the unique value
\[
                    j(E)=10316097499609/5859375000 ,
\]
where only $q=5$ occurs outside two and three, and $d_5=12$.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:mod6}]
Use Lemma~\ref{lem:form6} and retain its notation.
A prime of order
one to three in $b,c$ or $d$ gives the desired bound. Otherwise
apply the classification to $9c-8b=d$, removing the common
factor supported on two and three and arranging signs. Thus
$x=9c/(8b)$ belongs to the union of the orbits of
$1/2,1/3,1/4,1/9$ under $x\mapsto 1-x$ and $x\mapsto1/x$.
For clarity, substituting $t=(8x-9)/9$ and omitting $t=0$
gives the following complete list grouped by $|a|$ after removing
factors two and three. In fact each initial $u$ contributes
$u,1-u,1/u,1/(1-u),u/(u-1),(u-1)/u$, with repetitions removed.
The orbit of $1/2$ has size three and the other three have size six.
Exactly $x=9/8$ must be omitted, leaving twenty parameters.
\[
\begin{array}{c|l}
1&-1/3,\ 1/3\\
25&-25/9\\
\text{squarefree and greater than one}
 &-73/9,-11/3,-17/9,-13/9,-35/27,-10/9,\\
 &-73/81,-7/9,-19/27,-5/9,-11/27,-17/81,\\
 &5/27,7/9,5/3,23/9,7
\end{array}
\]
The first row gives the excluded invariants, the second the stated
exception, and the last gives $d_q=6$ at any remaining prime of $a$.
All these pole orders are prime to every $\ell\ge5$.
The same proof by inertia applies because a rational cyclic
isogeny of degree $6\ell$ is also impossible for $\ell\ge5$.
The exceptional $t=-25/9$ is nonsingular and realizes the bound.
\end{proof}

\section{Code and reproducibility}
The Zenodo supplement contains code and outputs~\cite{data}, \href{https://doi.org/10.5281/zenodo.25250981}{doi:10.5281/zenodo.25250981}.
The calculation in \path{XIIIa/checks/modular_check.py} uses only
Python's standard library and exact fractions. From the root of the
companion archive run
\begin{quote}\small
\verb|python3 XIIIa/checks/modular_check.py|
\end{quote}
with assertions enabled. The functions \verb|j8| and \verb|j6|
evaluate the two rational functions in Sections~\ref{sec:mod8}
and~\ref{sec:6}. The function \verb|outside| discards all factors
of two and three. After checking the four exceptional degree-eight
values, the program closes the four fractions under the two
generators, checks that twenty parameters survive, and prints
$t$, the remaining part of $|a|$, and $j(E)$ in that order.
It checks that the part of each reduced denominator outside two and
three is the sixth power of the second column, including $25^6$ in
the exceptional case. Compare with \path{XIIIa/checks/modular_check.txt}.
The finite list is derived by hand in Section~\ref{sec:6}. All results are independent of executing the script. It
does not test Hypothesis~\ref{hyp:sum} or the Galois arguments.

A second check concerns the sufficient separation test on the
degree-eight integral slice of Theorem~\ref{dense}. Run
\begin{quote}\small
\verb|python3 XIIIa/checks/separation.py|\\
\verb|python3 XIIIa/checks/separation.py --gpu|
\end{quote}
The first command uses Python's standard library. The optional
second command requires NumPy, CuPy and a compatible CUDA device.
For $2\le t\le200000$ put $f(t)=t^3-t$. Let $A_t$ be the
primes $q\ge5$ dividing $f(t)$ and $B_t$ those with valuations
one through four. A pair fails separation exactly when
$B_t\subseteq A_s$ and $B_s\subseteq A_t$. Equivalently the
two intervals of sets $[B_t,A_t]$ and $[B_s,A_s]$ intersect,
since their common candidate is $B_t\cup B_s$. The CPU program
groups equal sets encoded as squarefree products. Each of the
three consecutive factors has at most one prime to exponent
at least five outside two and three, since $200001<(5\cdot7)^5$.
The GPU program tests the two inclusions directly by divisibility
for every unordered pair. The products are at most $200000^3$,
within signed 64-bit range. Both runs gave the same list and
digest in \path{XIIIa/checks/separation.txt}. Among
$19{,}999{,}700{,}001$ pairs, $21$ are inconclusive. These
pairs give no inference of Galois dependence. This comparison
uses the entire interval before any deletion and plays no part
in the asymptotic argument.

\section{Conclusions}
At degree eight, poles chosen separately in each residual
characteristic give the full image and the prime-power field
equalities. The contribution at the residue characteristic
to the intersection with $L_q$ is determined by its abelian
part. The pairwise criterion gives full simultaneous images
even when many curves share poles. In degrees six and eight
one set of rational parameters has this property with
$O_\epsilon(X^{2/3+\epsilon})$ exceptions in the weighted
region $tu^6\le X$. The bounded pole assertions for arbitrary
individual curves retain the stated primitive-sum hypotheses.

\section*{Use of artificial intelligence}
ChatGPT and Codex were used to locate references, explore and review
arguments, check finite calculations and edit the exposition.

\end{document}